\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}
\usepackage{graphicx}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{thmone}{Theorem 1}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\sgn}{\operatorname{sgn}}

\title[The limit map of perpendicular beams II]{The limit map of perpendicular beams in right triangles II: rooms and the
Aaronson--Keane walk}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}

\begin{abstract}
In a right triangle whose acute angle tends to $0$ inside a continued-fraction panel, the perpendicular billiard trajectories
from a leg have a limit: a reversible piecewise translation $T_G$ of $\Z \times \R$, with $G \in (0, 1)$ the position of the
angle in its panel. We show that $T_G$ is built from rooms: each pair of adjacent levels $j$, $j + 1$ has, after a shift, the
labels and translations of the first pair of levels of $T_{(2j + 1)G}$, and differs from it only in the test that decides the
direction of a step; for $G < \frac12$ that first pair is the Aaronson--Keane walk of the rotation by $\{1/(2G)\}$. For $G \in (0, \frac16) \cup (\frac14, \frac12)$ other than the corners $G = 1/(2J(J + 1))$ between scales,
every launch from the leg follows a single walk built from the rooms until it climbs past a fixed level. The rooms so reduce the launches of $T_G$, the limit of the perpendicular beams of thin right triangles, to Aaronson--Keane walks of the rotations by $\{1/(2(2j + 1)G)\}$, one per room; the later papers of this series
use them to find finite points of $T_G$ and to describe its parameter atlas.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The perpendicular billiard of a right triangle has a limit as its acute angle $\alpha$ tends to $0$ \cite{FPC}, studied as a
map in \cite{TGI}: with $2\alpha/\pi = 1/(m + G)$, $m = \lfloor \pi/(2\alpha) \rfloor$, and $m \to \infty$ at fixed $G \in (0, 1)$, the
billiard becomes the map
\[ T_G(\mu, y) = (\mu', y'), \qquad \mu' = \mu + \sgn y, \quad y' = 2\langle y - \mu'G\rangle - y, \]
of $\Z \times \R$, where $\langle z \rangle := z - \lfloor z + \frac12 \rfloor$; $\mu$ is the \emph{level}. (The billiard trajectories
leaving a leg perpendicularly are periodic for almost every start and come in open strips, the \emph{beams} \cite{CHK95}; the
angles with a given $m$ form a \emph{panel}.) A \emph{launch} is a
state $(0, s/2)$, $s \in (0, 1)$, of the \emph{leg}, and its orbit \emph{folds} when it reaches the set $\{T_G(\mu, y) = (-\mu -
\sgn y, y)\}$ of states whose next state is their mirror image under the reversing involution of Section~\ref{sec:fromI}: the
perpendicular hit that closes a beam. \cite{TGI} studies the cells and the finite points of $T_G$ through an
integer atlas. This paper describes the map itself, level by level: it is made of copies of one rotation-driven walk, with one rotation number per room.

For $j \in \Z$ the levels $j$ and $j + 1$ form \emph{room} $j$, and $G_j := (2j + 1)G$. A state of room $j$ on its lower level has
a \emph{height} $h \in \Z$ and a \emph{phase} in $[0, 1)$ (Section~\ref{sec:rooms}). For $\theta \in \R$ let $A(\theta)$ be the
first-return partition of the Aaronson--Keane walk of the rotation by $\theta$ (Section~\ref{sec:AK}), and $\Psi_\theta$ the map that
reflects each of its cells in its centre. Write $\xi := 1/(2G)$; for an integer $K \ge -1$ the \emph{scale} $K$ is the set of $G$
with $(K+1)(K+2) < \xi < (K+2)(K+3)$. Its \emph{bottom strip} is $(K+2)(K+3) - 1 < \xi < (K+2)(K+3)$; for $K \ge 0$ its
\emph{middle strip} is $(K+2)^2 \le \xi \le (K+2)(K+3) - 1$, and the rest, $\xi < (K+2)^2$, its \emph{upper strip}. 
The thresholds say how far a launch climbs and how often it walks: a launch $s$ climbs straight through room $j$ exactly when $s >
2(j+1)(j+2)G$ (we prove this with Theorem~\ref{thm:NFK}), which some $s < 1$ does exactly when $\xi > (j+1)(j+2)$; so on scale $K$ the launches above
$s_K = 2(K+1)(K+2)G$ climb straight to room $K + 1$, and none further. The walk of (iii) below runs on $[0, B]$, $B = (K+2)^2G$, and makes at most one
excursion when $B \le \frac12$, i.e.\ $\xi \ge (K+2)^2$: on the bottom and the middle strip.
In (ii) the identification is new; the landing and the rules are those of \cite{AK26}, restated for use in (iii).

\begin{thmone}
\begin{enumerate}
\item \textup{(Pairs.)} Move the levels $j$, $j + 1$ to $0$, $1$ and shift $y$ to $\tilde y := y + jG$ on level $j$ and $\tilde y :=
y - jG$ on level $j + 1$. Then on room $j$ the map $T_G$ has the labels and translations of the first pair of levels of
$T_{G_j}$, and differs from it only in the test that decides the direction of a step: $T_G$ tests the sign of $\tilde y - jG$
on level $j$ and of $\tilde y + jG$ on level $j + 1$, where $T_{G_j}$ tests the sign of $\tilde y$.
\item \textup{(Walk.)} For $0 < G' < \frac12$ the first pair of $T_{G'}$ is the Aaronson--Keane walk at $\theta = \{1/(2G')\}$: a
state of height $0$ and phase in $[0, G')$ makes one excursion of double steps \textup{(}a step up, then a step down\textup{)},
which, if it returns, lands at the reflection of its start in its own
cell of $A(\theta)$ \cite[Corollary~6.2]{AK26}; and
$A(\theta)$ is generated by the three renormalization rules (P), (D), (R2) of \cite[Lemma~2.1]{AK26}. For $G' < \frac14$ no
state that $T_{G'}$ reaches from the leg starts such an excursion; inside $T_G$ the excursion is started from the room above,
by its step down \textup{(}a \emph{virtual} state, Section~\ref{sec:rooms}\textup{)}.
\item \textup{(Normal form.)} Let $G$ lie in scale $K \ge -1$, with $G < \frac12$ if $K = -1$ and $G < \frac16$ if $K = 0$. Then the launches below $s_K :=
2(K+1)(K+2)G$ fold down the rooms, and every other launch climbs to room $K + 1$ and there either folds with no excursion or, up to level $K + 2$, follows from $u := s/2 + \frac12 - B$ the walk $u
\mapsto 1 - \Phi(u)$ on $[0, B]$, $B := (K + 2)^2G$, where $\Phi$ is the involution that on the $K + 2$
consecutive blocks of lengths $G_{K+1}, \dots, G_0$ acts as $\Psi_{\theta_j}$, $\theta_j := \{1/(2G_j)\}$, read in the decreasing affine
chart of block $j$ onto $[0, 1]$; with $v := \Phi(u)$, the orbit climbs to level $K + 3$ if $v < \frac12 - (K + 2)G$, folds if
$\frac12 - (K + 2)G \le v \le 1 - B$, and otherwise continues from $1 - v$.
\end{enumerate}
\end{thmone}
In words, (iii) says: a launch above $s_K$ climbs the rooms at height $0$ to room $K + 1$, arriving at phase $u$; it falls
through the rooms below, each step down the second half of an up-and-down step of the next room, to the room $j$ whose block
contains $u$; there it makes one Aaronson--Keane excursion, which by (ii) lands at the reflection of its start in its cell,
i.e.\ at $\Phi(u)$ in the chart; and it climbs straight back to room $K + 1$, arriving at $1 - \Phi(u)$ (Figure~\ref{fig:blocks}).

Part (i) is Lemma~\ref{lem:pairs}, (ii) Lemma~\ref{lem:firstpairAK} with \cite[Lemma~2.1, Corollary~6.2]{AK26}, and
(iii) Theorem~\ref{thm:NFK}, which also states where the walk starts and when it stops. Figure~\ref{fig:rooms} shows the
rooms at one point.
\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig_rooms.pdf}
\caption{The level $\mu_\nu$ of $X_\nu = T_G^\nu X_0$ against the step $\nu$, up to the fold, for one launch in each of the four cells
of the leg at the finite point $G = \frac3{68}$ (scale $K = 1$, $\xi = [11; 3]$); rooms $0, 1, 2$ shaded. The dashed line marks $s_K = \frac9{17}$. The cells below
$s_K$ fold below level $K + 2 = 3$. The cells above $s_K$ climb to level $3$; in $(\frac9{17}, \frac{10}{17})$ the orbit then
stays in room $0$, its level alternating $0, 1$, before it climbs back to level $3$ and folds. The second half of each period
retraces the first under $\iota$ \cite[Prop.~0(i)]{TGI}. Cells computed exactly.}
\label{fig:rooms}
\end{figure}
Part (iii) of Theorem~1 has three limits: it describes launches, not every orbit; it covers $G \in (0, \frac16) \cup (\frac14,
\frac12)$ off the \emph{corners} $\xi = J(J + 1)$, $J \ge 2$, which lie in no scale and are finite points by a direct argument \cite[Prop.~3.3]{TGIB}; and it follows a launch only up to level $K + 2$. Above $\frac12$ the first pair is not an Aaronson--Keane walk ((ii) needs
$G' < \frac12$); there no $G \in (\frac12, 1)$ is a finite point (Proposition~I.4.7). Inside $(0, \frac12)$, (iii) needs every room
below the top to be a first pair at a parameter $G_j < \frac12$; on $(\frac16, \frac14)$, the upper part of scale $0$, $G_1 = 3G \ge
\frac12$ and room $1$ is not of this kind (an orbit passes between the rooms through a \emph{door}; its finite points are open, \cite[Problem~3]{TGIB}); and an orbit that climbs to
level $K + 3$ leaves the rooms that (iii) describes.
Part (i) is structural: it reduces every room to the first pair at another parameter. In (ii) the walk is that of
Aaronson and Keane \cite{AK}; what is new here is that the first pair of $T_{G'}$ is this walk. Its return-to-zero partition at
every $\theta$ (Ralston's rules \cite[\S3]{Ral} extended to every $\theta$, the rung, cells onto cells) and the landing at the
reflection of the start in its own cell are proved in the companion paper \cite{AK26}, which uses nothing from $T_G$.
\emph{Why the rooms.} At irrational angles the unfolding of a right triangle is a translation surface of infinite genus
\cite{Val09}, out of reach of the renormalization of compact translation surfaces, and its perpendicular beams are hard to see directly.
In large panels they follow $T_G$, one step per hit, the level being the
winding of the trajectory's direction and $y$ its moment about the acute vertex \cite{FPC}; and finite perpendicular-beam
partitions in large panels can accumulate only at finite points of $T_G$ \cite[Thm.~1(3)]{FPC}. On $(0, \frac16) \cup (\frac14, \frac12)$, off the corners, and up to level $K + 2$,
Theorem~1 turns the question which launches close, and by what route, into a question about Aaronson--Keane walks, of the
rotations by $\theta_j = \{\xi/(2j + 1)\}$, read room by room; this is how \cite{TGIB} and \cite{TGIV} find finite points, and through
\cite{FPC} angles with finitely many beams. 
In the other direction, the Aaronson--Keane walk, studied for its own sake since \cite{AK}, already has a geometric home: the
infinite staircase, a $\Z$-cover of the torus whose linear flow returns to the walk's cylinder map \cite{HHW13, ADDS15}. The
nearest billiard is the $45^\circ$ right triangle, where the counter of Wang, Casati and Prosen \cite{WCP14} is a $\pm 1$ cocycle
over a circle rotation, of Veech's product type rather than an additive walk, whose growth a continued-fraction parity condition
controls \cite{HMSJO23}. Theorem~1 puts the walk itself in the billiard of every thin right triangle: while the winding of a perpendicular trajectory in a thin right triangle alternates
between two adjacent values, the integer part of its shifted moment follows, with pauses, the Aaronson--Keane walk.

The rooms are the common tool of the later papers of this series: \cite{TGIB} classifies with them the finite points
that stay in their scale on the bottom strip of every scale, and \cite{TGIV}, \cite{TGV} use the walk and its rules to describe
the parameter atlas of $T_G$. The classification of \cite{TGIB} uses (iii) only where an orbit
makes a single excursion; the full walk, a ping-pong between $\Phi$ and $u \mapsto 1 - u$, is the tool for the upper strips of
the scales, where finite points are not yet classified; we prove nothing here about it, and whether it stops, and after how
many excursions, is open.
Since $\Phi$ reflects each cell in its centre, the walk is the orbit of the piecewise translation $u \mapsto 1 - \Phi(u)$ on the
cells of $[0, B]$, an interval exchange with holes, stopped when $\Phi(u)$ leaves $(1 - B, B]$ (Theorem~\ref{thm:NFK});
measure preservation alone does not make almost every orbit stop.

Piecewise isometries whose first-return maps reproduce the family at a renormalized parameter are known: one-parameter
families of piecewise isometries of a rhombus \cite{LV16}, the octagonal polygon exchanges \cite{Sch14}, and the polygon
exchanges of corner percolation \cite{Hoo13}, whose renormalization rests on the same step for the rotation and its half-circle
coding, at every rotation number \cite[Thm.~26]{Hoo13}, and whose parameter map $t \mapsto t/(1 - 2t)$, taken modulo $t \mapsto -t$ and $t
\mapsto 1 - t$, is the chain of rules (P), (D), (R2) of \cite[Lemma~2.1]{AK26}. A related kicked system is the
steep standard map \cite{ADDW18}, a rotation kicked according to the side of $\frac12$ on which its position lies, with an
integer level. 


\subsection*{Notation}
The parameter appears in several coordinates; all are functions of $G$. So does the state:
\begin{center}\small
\begin{tabular}{lll}
$\xi = 1/(2G)$ & the scales & \S\S\ref{sec:intro}, \ref{sec:rooms} \\
$G_j = (2j + 1)G$ & the parameter of room $j$ & \S\S\ref{sec:AK}, \ref{sec:rooms} \\
$\theta_j = \{1/(2G_j)\}$ & rotations of the rooms & \S\S\ref{sec:AK}, \ref{sec:rooms} \\[3pt]
$(\mu, y)$ & a state of $T_G$: level and position & \S\ref{sec:fromI} \\
$(h, x)$ & height and phase on the lower level of a room & \S\S\ref{sec:AK}, \ref{sec:rooms} \\
$u_0, u_i$; $v$ & points of the rotation; the start coordinate & \S\ref{sec:AK} \\
$u$; $v = \Phi(u)$ & the top-room walk and its landing & \S\ref{sec:rooms} \\
$\omega = x/(2G')$ & the rotation coordinate of a room & \S\ref{sec:AK} \\
$\tilde y$, $z = h + x$ & shifted position in a room & \S\S\ref{sec:AK}, \ref{sec:rooms} \\
$t_j$ & chart of block $j$ & \S\ref{sec:rooms}
\end{tabular}
\end{center}
The walk of Theorem~\ref{thm:NFK} runs on $u = s/2 + \frac12 - B$, read in each block through a chart onto the starts of an
Aaronson--Keane walk (Section~\ref{sec:AK}).

\subsection*{Organisation}
Section~\ref{sec:fromI} recalls what we use from \cite{TGI}. Section~\ref{sec:AK} recalls the Aaronson--Keane walk from
\cite{AK26}, identifies the pairs of levels with it (with the cuts and the time law used by the later papers), and proves Theorem~1(i), (ii), and Section~\ref{sec:rooms} proves Theorem~1(iii) from the rooms. No proof depends on a computation. The programs that draw the figures and check the examples
are deposited at \url{https://github.com/josh-boorstein/billiards}, directory \texttt{tg\_limit\_map/}, release v1.9, archived at
Zenodo as \href{https://doi.org/10.5281/zenodo.25126579}{doi:10.5281/zenodo.25126579}.

\section{What we use from the companion paper}\label{sec:fromI}
We use only the definitions of \cite{TGI}: the map $T_G$ (Definition~I.2.1), its levels, the leg, launches and the fold;
cells and finite points (Definition~I.2.3); and the involution $\iota(\mu, y) := (-\mu - \sgn y, y)$, which conjugates
$T_G$ to its inverse (Lemma~I.2.2). A \emph{cell} is a maximal interval of launches that reach the fold with the same
itinerary, and $G$ is a \emph{finite point} if finitely many cells cover $(0, 1)$ up to finitely many launches. We say a launch \emph{climbs} if its orbit leaves the first pair of levels, and a cell climbs if its launches do.
Beyond these definitions, remarks cite Proposition~I.4.7 and \cite[Prop.~0(i)]{TGI}.
For a state $(\mu, y)$ and $\epsilon \in \{\pm1\}$ let $T_G^\epsilon(\mu, y) := (\mu + \epsilon, y - 2c)$, where $c$ is the point of
$(\mu + \epsilon)G + \Z$ with $y - c \in [-\frac12, \frac12)$; so $T_G(\mu, y) = T_G^{\sgn y}(\mu, y)$, and $T_G$ depends only on
$G \bmod 1$.

\section{The Aaronson--Keane walk and the pairs of levels}\label{sec:AK}

This section proves Theorem~1(i), (ii): it identifies the first pair of levels of $T_{G'}$, for every $G' \in (0, \frac12)$, with
the first-return partition of the Aaronson--Keane walk, and every pair of levels of $T_G$ with a first pair. The partition itself
is the subject of \cite{AK26}; we recall the definitions and what we use. Besides what Theorem~1 needs, this section records two
facts that the later papers of the series use and this one does not: the cuts (Lemma~\ref{lem:firstpairAK}(v)) and the time law
(Lemma~\ref{lem:timelaw}).

\subsection{The walk}
For $\theta \in \R$ let the rotation $u \mapsto u + \theta$ act on $\R/\Z$, whose points we represent in $(0, 1]$, and put
$f(u) := -1$ for $u \in (0, \frac12]$, $f(u) := +1$ for $u \in (\frac12, 1]$. For a \emph{start} $u_0 \in (\frac12, 1]$ put
$u_i := u_0 + i\theta \pmod 1$, $S_n(u_0) := \sum_{i < n} f(u_i)$, and let $\tau = \tau_\theta(u_0) \in \{2, 3, \dots, \infty\}$ be
the first $n \ge 1$ with $S_n(u_0) = 0$ (note $S_1 = 1$). This is the deterministic random walk of Aaronson and Keane
\cite{AK}; for its modern theory see \cite{ADDS15}, for its renormalization by first returns to intervals symmetric about
$\frac12$ \cite{CR25}, and for its organization by the even continued fraction of $|1 - 2\theta|$ \cite{DS26}. On the starts we use the coordinate $v := 2(1 - u_0) \in [0, 1)$. A \emph{cell} \textup{(}of the walk, not to be confused with the cells of launches of Section~\ref{sec:fromI}\textup{)} is a maximal open interval of
starts on which $\tau < \infty$ and $u_i \notin \{\frac12, 1\}$ for $0 < i < \tau$; on a cell the return time $\tau$ and the
word $(f(u_i))_{i < \tau}$ are constant. Write $A(\theta)$ for the partition of $[0, 1)$, in $v$, into the cells and the
\emph{non-returning set} $\{\tau = \infty\}$, up to the countable set of starts that meet a cut. It depends only on
$\theta \bmod 1$.

We use three facts from \cite{AK26}. \emph{Ralston's rules} \cite[Lemma~2.1]{AK26}, after \cite[\S3]{Ral}, at
every $\theta$: (P) $A(\theta + 1) = A(\theta)$; (D) $A(1 - \theta)$ is the image of $A(\theta)$ under $v \mapsto 1 - v$; (R2) for
$0 < \theta < \frac12$, $[0, 2\theta)$ is a cell, with $\tau = 2$ (the \emph{rung}), and $v \mapsto v' := (v - 2\theta)/(1 - 2\theta)$
carries the restriction of $A(\theta)$ to $[2\theta, 1)$ onto $A(\theta')$, $\theta' := \theta/(1 - 2\theta)$, cells onto cells and
the non-returning set onto the non-returning set. Iterating them is Ralston's renormalization; the rotation numbers it produces
form the \emph{chain} of $\theta$.
\emph{The cell reflection} \cite[Corollary~6.2]{AK26}: for a start with $\tau
< \infty$ the last point $u_{\tau - 1}$ lies in $(0, \frac12]$, and $\Psi_\theta(v) := 2u_{\tau - 1}$, defined on the cells of
$A(\theta)$, reflects each cell in its centre; in particular $\Psi_\theta$ is an involution.

\subsection{\texorpdfstring{The first pair below $\frac12$}{The first pair below 1/2}}
Let $0 < G' < \frac12$ and $\theta := \{1/(2G')\}$. For a state $(0, y)$ of $T_{G'}$ write
\[ z := y + \tfrac12 - G' = h + x, \qquad h \in \Z, \quad x \in [0, 1), \]
the \emph{height} $h$ and the \emph{phase} $x$, and put $F(z) := z - 2G' +
2\cdot\mathbf 1[x < G']$. In phase and height, $F$ is $x \mapsto x - 2G' \pmod 1$, and it changes $h$ by $+1$, $-1$, $0$ for
$x \in [0, G')$, $[G', 2G')$, $[2G', 1)$ (Figure~\ref{fig:room}(a)).
\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig_room.pdf}
\caption{One room. (a) Lemma~\ref{lem:firstpairAK} at $G' = \frac2{13}$, $\theta = \{1/(2G')\} = \frac14$: the $F$-orbit of
the state of height $0$ and phase $x_0 = \frac1{78}$, phase against the step of $F$, with the height $h$ above. On $[0, G')$ a
step of $F$ raises the height, on $[G', 2G')$ it lowers it, and on $[2G', 1)$ the phase drifts down by $2G'$ at constant height.
The visits $\omega_0, \dots, \omega_3$ to $[0, 2G')$, read as $\omega = x/(2G')$, rotate by $\theta$, and their heights are the
Aaronson--Keane walk. The orbit lands in $[1 - G', 1)$ (hatched) at height $0$, at the reflection of its start $v = \frac{11}{12}$
in its cell $[\frac12, 1)$ of $A(\frac14)$: $\Psi_{1/4}(\frac{11}{12}) = \frac7{12}$ \cite[Corollary~6.2]{AK26}. (b) The arc
removal in the proof of \cite[Lemma~2.1~(R2)]{AK26}, the rule of Theorem~1(ii), at $\theta = \frac14$: the arcs $A_\pm$ (hatched) collapse to points, the
increments $-1$ (orange) and $+1$ (blue) of what remains are kept, and after rescaling the first return is the rotation by
$\theta' = \frac12$; the starts in $A_+$ form the rung. Computed exactly.}
\label{fig:room}
\end{figure}

\begin{lemma}\label{lem:firstpairAK}
\begin{enumerate}
\item \textup{(Two steps.)} Let $(0, y)$ have height $h \ge 0$ and $y > 0$. Then $T_{G'}(0, y) = (1, y_1)$ with $y_1 = x - h -
\frac12 - G'$; so the orbit climbs \textup{(}$y_1 > 0$\textup{)} if and only if $h = 0$ and $x > \frac12 + G'$, and $(1, y_1)$
is on the fold if and only if $h = 0$ and $G' \le x < \frac12 + G'$. If $y_1 < 0$, then $T_{G'}(1, y_1) = (0, y_2)$ with $y_2 +
\frac12 - G' = F(z)$. The formulas for $y_1$ and for $y_2 + \frac12 - G' = F(z)$ hold for every $(h, x)$ as the composite of a
step up and then a step down \textup{(}$T^{+}_{G'}$, then $T^{-}_{G'}$, Section~\ref{sec:fromI}\textup{)}, whatever
the signs of $y$ and $y_1$; the hypotheses are needed only for these to be the steps of $T_{G'}$.
\item \textup{(Inducing.)} From a phase $x \in [0, 2G')$ the $F$-orbit moves to the phase $x + 1 - 2G'$ and then makes $k =
\lfloor (x + 1 - 2G')/(2G') \rfloor$ steps of $-2G'$ at constant height before its phase re-enters $[0, 2G')$. In $\omega :=
x/(2G') \in [0, 1)$ the first return to $[0, 2G')$ is the rotation $\omega \mapsto \omega + \theta \pmod 1$, and the height
changes by $+1$ on $\omega \in [0, \frac12)$ and by $-1$ on $\omega \in [\frac12, 1)$.
\item \textup{(The walk.)} Let a state have height $0$ and phase $x_0 \in [0, G')$, and put $u_0 := x_0/(2G') + \frac12$, the
start with $v = 1 - x_0/G'$. Along the $F$-orbit, the $i$-th visit to $[0, 2G')$ \textup{(}$i = 0$ the state
itself\textup{)} has height $S_i(u_0)$ and $\omega_i \equiv u_i - \frac12$, the walk of $A(\theta)$; in between the height is
constant and $\ge 1$. If $\tau = \tau_\theta(u_0) < \infty$, the orbit first returns to height $0$ right after the visit
$\tau - 1$, at a phase $x_\mathrm{land} \in [1 - G', 1)$ with
\[ (x_\mathrm{land} - 1 + G')/G' = 2u_{\tau - 1} = \Psi_\theta(v); \]
if $\tau = \infty$ it never returns to height $0$.
\item \textup{(The first pair of $T_{G'}$.)} Let a state $(0, y)$ have height $0$ and phase $x_0 \in (\frac12 - G', G')$.
Then its $T_{G'}$-orbit follows \textup{(iii)}: no state at height $\ge 1$ climbs or is on the fold. If $\tau < \infty$, the
orbit stops at the landing state, which climbs if $u_{\tau - 1} > 1 - 1/(4G')$ and folds if $u_{\tau - 1} < 1 - 1/(4G')$
\textup{(}the \emph{exit cut}\textup{)}; if $\tau = \infty$ it never folds and never leaves the levels $0, 1$. A launch $(0,
s/2)$, $s \in (0, 1)$, has height $0$ and phase $x_0 = (s + 1 - 2G')/2$; if $x_0 \ge G'$ \textup{(}always if $G' \le
\frac14$\textup{)} it folds at once if $s < 4G'$ and climbs at once if $s > 4G'$.
\item \textup{(Cuts.)} In \textup{(iii)} with $\tau < \infty$, whether the start is a state of $T_{G'}$ or a virtual state \textup{(}one
of which only the second step is taken\textup{)}, the cut points of $T_{G'}$ met from the start's second step to the landing are the
starts at which some $u_i$, $0 \le i < \tau$, lies in $\{\frac12, 1\}$; so two starts $x_0 \in [0, G')$ have the same itinerary over
that stretch if and only if they lie in one cell of $A(\theta)$. In \textup{(iv)}, the partition of the starts
$x_0 \in (\frac12 - G', G')$ by their $T_{G'}$-itineraries up to the stop is the restriction of $A(\theta)$ to $v \in (0, 2
- 1/(2G'))$, refined by the exit cut.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The step from level $0$ to level $1$ uses the point $c$ of $G' + \Z$ with $y - c \in [-\frac12, \frac12)$; as $y - G' = h
+ x - \frac12$, this is $c = h + G'$, and $y_1 = y - 2c = x - h - \frac12 - G'$. With $x < 1$ and $h \ge 0$, $y_1 > 0$ forces
$h = 0$ and $x > \frac12 + G'$. The state $(1, y_1)$ with $y_1 < 0$ is on the fold if and only if the next label is $0$, i.e.\
$y_1 \in [-\frac12, 0)$; for $h \ge 1$, $y_1 < -\frac12$, and for $h = 0$ this is $G' \le x < \frac12 + G'$. The step back
uses the integer nearest to $y_1$: since $y_1 + h \in [-\frac12 - G', \frac12 - G')$ and $G' < \frac12$, it is $-h$ if $x \ge
G'$ and $-h - 1$ if $x < G'$. So $y_2 = y_1 + 2h$, resp.\ $y_1 + 2h + 2$, i.e.\ $z_2 = z - 2G' + 2\cdot\mathbf 1[x < G']$. For
$x \in [0, G')$ the new phase $x + 1 - 2G'$ lies in $[1 - 2G', 1 - G') \subset [0, 1)$ and the height rises by one; for $x \in
[G', 2G')$ it lies in $[1 - G', 1)$ and the height drops by one; for $x \in [2G', 1)$ the phase is $x - 2G'$.

(ii) We induce on $[0, 2G')$, the set of phases at which the height changes. From $x \in [0, 2G')$ the next phase is $x + 1 -
2G'$, with height $h \pm 1$, and every phase in $[2G', 1)$ moves down by
$2G'$ at constant height; the phase re-enters $[0, 2G')$ after $k$ such moves, at $x + 1 - 2G'(k + 1) \in [0, 2G')$, i.e.\
at $(x + 1) \bmod 2G'$. In $\omega$ this is $\omega \mapsto \omega + 1/(2G') \equiv \omega + \theta \pmod 1$, and the height
changes only at the first of these steps, by $+1$ for $x < G'$ and by $-1$ for $x \ge G'$.

(iii) Put $u_i := \omega_i + \frac12 \pmod 1$. By (ii), $u_{i+1} = u_i + \theta$, and the height after the visit $i$ changes by
$+1$ if $\omega_i \in [0, \frac12)$, i.e.\ $u_i \in [\frac12, 1)$, and by $-1$ if $u_i \in [0, \frac12)$: up to the end
points, the increments $f(u_i)$ of the Aaronson--Keane walk, conjugated by $\omega \mapsto \omega + \frac12$. With height $0$
at the visit $0$, the height at the visit $i$ is $S_i(u_0)$, and between visits it is constant. The first return to height
$0$ is the step from the visit $\tau - 1$, a step $-1$ from the phase $x_\mathrm{last} = 2G'\omega_{\tau-1} \in [G', 2G')$ to
$x_\mathrm{land} = x_\mathrm{last} + 1 - 2G' \in [1 - G', 1)$; and $u_{\tau-1} = \omega_{\tau-1} - \frac12$, so $2u_{\tau-1} =
x_\mathrm{last}/G' - 1 = (x_\mathrm{land} - 1 + G')/G'$. The last identity of (iii) is \cite[Corollary~6.2]{AK26}.

(iv) A state at height $h \ge 1$ has $y = z - \frac12 + G' > 0$, and by (i) it neither climbs nor reaches the fold; the start
has $y = x_0 - \frac12 + G' > 0$ and $x_0 < G'$, so by (i) its first two steps are $F$. So the $T_{G'}$-orbit follows (iii) up
to the landing. The landing state has height $0$ and phase $x_\mathrm{land} \ge 1 - G' \ge G'$, so by (i) it folds if
$x_\mathrm{land} < \frac12 + G'$ and climbs if $x_\mathrm{land} > \frac12 + G'$; with $x_\mathrm{land} = 2G'(u_{\tau-1} + \frac12)
+ 1 - 2G'$ this is $u_{\tau - 1} \lessgtr 1 - 1/(4G')$. A launch has $z = (s + 1)/2 - G' \in [0, 1)$, so height $0$ and the
stated phase; if $x_0 \ge G'$, by (i) it folds if $x_0 < \frac12 + G'$, i.e.\ $s < 4G'$, and climbs if $s > 4G'$; and $x_0 \ge
\frac12 - G' > G'$ when $G' < \frac14$.

(v) Along the $F$-orbit the cuts of $T_{G'}$ are $y - G' \in \frac12 + \Z$ at the step up, i.e.\ $x = 0$, and $y_1 \in \frac12 +
\Z$ at the step down, i.e.\ $x = G'$ (the cuts $y = 0$ and $y_1 = 0$ do not occur before the landing: heights $\ge 1$ have $y >
0$ and $y_1 < -\frac12$, and the state on level $1$ reached from the start has $y_1 = x_0 - \frac12 - G' < 0$; the start's own level test, $y > 0$, enters only
in (iv), where it holds). The phases in $[2G', 1)$ meet neither. At a visit, $x = 0$
is $\omega_i = 0$, i.e.\ $u_i = \frac12$, and $x = G'$ is $\omega_i = \frac12$, i.e.\ $u_i = 1$. The number $k$ of steps
between visits changes only where $(x + 1)/(2G') \in \Z$, i.e.\ where the next visit has $\omega = 0$, a cut of the same kind.
So two starts have the same itinerary up to the landing if and only if they lie in one cell of $A(\theta)$; at the landing
the only further cut is the exit cut ($y_1 = 0$, i.e.\ $x_\mathrm{land} = \frac12 + G'$). Finally, $x_0 \in (\frac12 - G', G')$
is $v = 1 - x_0/G' \in (0, 2 - 1/(2G'))$.
\end{proof}

\subsection{The time law}
For $\hat\theta \in \R$ and a start $u_0$ with $\tau = \tau_{\hat\theta}(u_0) < \infty$, let $\hat p = p_{\hat\theta}(u_0)$ be
the integer with $u_0 + (\tau - 1)\hat\theta - \hat p \in (0, \frac12]$, i.e.\ the lift of the last point; equivalently, the
return point lifted into $(\hat\theta, \hat\theta + \frac12]$ is $u_0 + \tau\hat\theta - \hat p$. Here $\hat\theta$ is not
reduced mod $1$: $\tau$ depends only on $\hat\theta \bmod 1$, but $\hat p$ does not.

\begin{lemma}[Count]\label{lem:timelaw}
In Lemma~\ref{lem:firstpairAK}\textup{(iii)}, let $\tau < \infty$ and let $N$ be the number of $F$-steps from the start to the
landing. Then $N = p_{\hat\theta}(u_0)$ with $\hat\theta := 1/(2G')$.
\end{lemma}
We know no reference for this count. 

\begin{proof}
In $\omega$, a step of $F$ from the phase $x$ to $x + 1 - 2G'$ adds $\hat\theta - 1$, and a step from $x \in [2G', 1)$ to $x
- 2G'$ adds $-1$, i.e.\ it adds $\hat\theta - 1$ and then subtracts $\hat\theta$ (a wrap). Of the $N$ steps from the start to the
landing, $\tau$ leave from a visit to $[0, 2G')$ (the points $u_0, \dots, u_{\tau-1}$) and $k := N - \tau$ from $[2G', 1)$. So
the landing has $\omega_N = \omega_0 + N(\hat\theta - 1) - k\hat\theta = \omega_0 + \tau\hat\theta - N$. It is the return point
only mod $1$; but $x_\mathrm{land} \in [1 - G', 1)$ gives $\omega_N \in [\hat\theta - \frac12, \hat\theta)$, so $\omega_N + \frac12
= u_0 + \tau\hat\theta - N$ lies in $(\hat\theta, \hat\theta + \frac12]$ up to an end point, and $N = \hat p$ by definition.
\end{proof}

\subsection{Pairs of levels}
With the steps $T_G^\pm$ of Section~\ref{sec:fromI}, for $j \in \Z$ put $G_j := (2j + 1)G$, $\psi_j := -jG$, and
\[ \Pi_j(j, y) := (0, y - \psi_j), \qquad \Pi_j(j + 1, y) := (1, y + \psi_j). \]
Figure~\ref{fig:pairs} shows the identification at one room.

\begin{lemma}\label{lem:pairs}
\begin{enumerate}
\item For a state $X$ on level $j$, $\Pi_j T_G^{+}(X) = T_{G_j}^{+}(\Pi_j X)$; for a state $X$ on level $j + 1$, $\Pi_j
T_G^{-}(X) = T_{G_j}^{-}(\Pi_j X)$. So on the levels $j$, $j + 1$ the maps $T_G$ and $\Pi_j^{-1}T_{G_j}\Pi_j$ have the
same labels and translations and differ only in the level test: writing $\Pi_j(\mu, y) = (\mu - j, \tilde y)$, $T_G$ uses
$\sgn y = \sgn(\tilde y + \psi_j)$ on level $j$ and $\sgn(\tilde y - \psi_j)$ on level $j + 1$, where $T_{G_j}$ uses $\sgn\tilde
y$.
\item An orbit leaves the levels $j$, $j + 1$ when the level test of $T_G$ fires: on level $j + 1$ with $y > 0$ \textup{(}it
enters the pair $j + 1$, $j + 2$ at its lower level\textup{)}, or on level $j$ with $y < 0$ \textup{(}it enters the pair $j -
1$, $j$ at its upper level\textup{)}. If the state at which the test fires was reached by a step inside the pair, from its other level, that step starts from a
state with $|y| < 1$.
\end{enumerate}
\end{lemma}
\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig_pairs.pdf}
\caption{Lemma~\ref{lem:pairs} at $G = \frac3{68}$, $j = 2$ ($G_j = \frac{15}{68}$, $jG = \frac6{68}$), computed exactly. (a) The
levels $j$, $j + 1$ of $T_G$ in the shifted coordinate $\tilde y$; (b) the first pair of $T_{G_j}$. Ticks: the labels of the step
that stays in the pair ($\Z + G_j$ on the lower level, $\Z$ on the upper); dotted: the level test; grey: where the step leaves the
pair; orange: where the two tests disagree, $(0, jG]$ below and $(-jG, 0]$ above. The state $\tilde y = \frac{27}{68}$ steps up
with the label $G_j$ in both, to $\tilde y = -\frac3{68}$; there $T_{G_j}$ steps down with the label $0$ (dashed), while $T_G$,
whose test reads $y = \tilde y + jG = \frac3{68} > 0$, leaves the room upward.}
\label{fig:pairs}
\end{figure}


\begin{proof}
(i) A step from level $j$ to level $j + 1$ uses $c \in \Z + (j + 1)G$; in the shifted coordinate it is $\tilde c = c - \psi_j \in
\Z + (2j + 1)G = \Z + G_j$, the label set of $T_{G_j}$ on level $1$. A step from level $j + 1$ to level $j$ uses $c \in \Z +
jG$, i.e.\ $\tilde c = c + \psi_j \in \Z$, the labels of $T_{G_j}$ on level $0$. The nearest-point rule is invariant under the
shift ($y - c = \tilde y - \tilde c$ in both cases), and $y' = y - 2c$ becomes $\tilde y' = \tilde y - 2\tilde c$ on both kinds
of step; the shift alternates because each step changes the level. The level test of $T_G$ is $\sgn y$, which is $\sgn(\tilde
y + \psi_j)$ on level $j$ and $\sgn(\tilde y - \psi_j)$ on level $j + 1$.

(ii) Inside the pair every step changes the level between $j$ and $j + 1$, so the orbit leaves only by the two moves stated.
Write $y = c + \delta$ with $|\delta| \le \frac12$, $c$ the label; then $T_G$ sends $y$ to $\delta - c$. If $|y| \ge 1$, then
$|c| \ge \frac12$ and the sign of $y$ is flipped, so the next step reverses the direction of the last one; two steps in the
same direction, which is what leaving the pair takes, therefore start from a state with $|y| < 1$.
\end{proof}


\section{Rooms}\label{sec:rooms}

This section uses the Aaronson--Keane walk and Ralston's rules as collected in Section~\ref{sec:AK}
(Lemma~\ref{lem:firstpairAK}; \cite[Lemma~2.1, Corollary~6.2]{AK26}).
Throughout this section $K \ge -1$ and $G$ lies in scale $K$, $(K+1)(K+2) < \xi < (K+2)(K+3)$; for $K = -1$ we assume in
addition $G < \frac12$, i.e.\ $\xi > 1$, the bottom strip of scale $-1$, and for $K = 0$ that $G < \frac16$, i.e.\ $\xi > 3$,
which contains the bottom and the middle strip of scale $0$. Put
\[ G_j := (2j + 1)G, \qquad 0 \le j \le K + 1. \]
Every $G_j$ is below $\frac12$: for $K \ge 1$ because $(2K + 3) \le (K+1)(K+2)$ and $2(K+1)(K+2)G < 1$, for $K = 0$ because $G
< \frac16$, and for $K = -1$, where there is one room, because $G < \frac12$. The levels $j$ and $j + 1$ form \emph{room} $j$. By Lemma~\ref{lem:pairs}, on room $j$ the map $T_G$ is the first
pair of $T_{G_j}$, read through the shift $\Pi_j$, with the level test of $T_G$. On level $j$ of room $j$ put $\tilde y := y +
jG$ and, as in Section~\ref{sec:AK} at $G' = G_j$,
\[ z := \tilde y + \tfrac12 - G_j = h + x, \qquad h \in \Z \text{ (the height)}, \quad x \in [0, 1) \text{ (the phase)}; \]
so $y = h + x - \frac12 + (j + 1)G$ on level $j$. By Lemma~\ref{lem:pairs}(i) and Lemma~\ref{lem:firstpairAK}(i), a step from
level $j$ up to level $j + 1$ followed by a step back (both taken, or only the second, for a virtual state below) is $z \mapsto F_j(z) := z - 2G_j + 2\cdot\mathbf 1[x < G_j]$, and the
state between the two steps is on level $j + 1$ at $y_1 = x - h - \frac12 - (j + 1)G$. We shall also use \emph{virtual}
states: pairs $(h, x)$ of room $j$ on level $j$ that the orbit does not visit, but whose second step it takes.

\subsection{The room walk}

\begin{proposition}\label{prop:roomwalk}
Let $0 \le j \le K + 1$.
\begin{enumerate}
\item A state of room $j$ on level $j$ goes down \textup{(}to level $j - 1$\textup{)} if and only if $h + x \le \frac12 - (j
+ 1)G$. For $j = 1$ the step down from $(1, y)$ is the fold if and only if $y \ge -\frac12$, where $y = h + x - \frac12 + 2G$.
\item The state on level $j + 1$ reached by the step up from a state of room $j$ of height $h$ and phase $x$ goes up again if
and only if $h = 0$ and $x > \frac12 + (j + 1)G$. If $j \le K$, it is then the state of room $j + 1$ of height $0$ and phase
$x - G_{j+1}$, and this state does not go down; if $j = K + 1$ the orbit reaches level $K + 3$.
\item If a state on level $j \ge 1$ goes down, with value $y$, its step down is the second step of $F_{j-1}$ from the virtual
state of room $j - 1$ of height $h_0$ and phase $x_0$ with $x_0 - h_0 = w := y + \frac12 + jG$.
\item At heights $h \ge 1$ neither \textup{(i)} nor \textup{(ii)} fires; a state of height $h \le -1$ goes down.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:pairs} the labels and translations on room $j$ are those of $T_{G_j}$ in the coordinate $\tilde y$, and the
level test is $\sgn y$. (i) On level $j$, $y = h + x - \frac12 + (j + 1)G$, and the orbit goes down if and only if $y \le 0$ ($\sgn 0 = -1$, Definition~I.2.1; the launches with some $y = 0$ form a countable set).
For $j = 1$ the step from $(1, y)$, $y \le 0$, to level $0$ uses the integer nearest to $y$, and it is the fold if and only if
that integer is $0$, i.e.\ $y \in [-\frac12, 0]$. (ii) The state on level $j + 1$ is at $y_1 = x - h - \frac12 - (j + 1)G$. Its
predecessor did not go down, so by (i) $h + x > \frac12 - (j + 1)G > 0$ and $h \ge 0$; with $x < 1$, $y_1 > 0$ if and only if
$h = 0$ and $x > \frac12 + (j + 1)G$. In room $j + 1$, whose lower level is $j + 1$, this state has $\tilde y = y_1 + (j + 1)G =
x - \frac12$, hence $z = x - G_{j+1}$, which lies in $(\frac12 - (j + 2)G, 1)$; so its height is $0$, its phase $x - G_{j+1}$,
and by (i) for room $j + 1$ it does not go down. (iii) The step from level $j$ to level $j - 1$ uses the labels $(j - 1)G +
\Z$; by Lemma~\ref{lem:pairs} for the pair $j - 1$, $j$ it is the step down of room $j - 1$, whose coordinate on level $j$ is
$\tilde y = y - (j - 1)G$. By Lemma~\ref{lem:firstpairAK}(i) at $G' = G_{j-1}$, the state on level $j$ reached from a state of
room $j - 1$ of height $h_0$ and phase $x_0$ has $\tilde y = x_0 - h_0 - \frac12 - G_{j-1}$, so $x_0 - h_0 = y + \frac12 + jG$;
and the step down depends on $\tilde y$ alone. (iv) At $h \ge 1$, $h + x \ge 1 > \frac12 - (j + 1)G$, and (ii) needs $h = 0$; at
$h \le -1$, $h + x < 0$.
\end{proof}

\subsection{The normal form}
Put
\[ \Sigma_j := \sum_{i = j + 1}^{K + 1} G_i \quad (0 \le j \le K + 1,\ \Sigma_{K+1} = 0), \qquad B := \Sigma_0 + G = (K + 2)^2 G, \]
so that the \emph{blocks} $[\Sigma_j, \Sigma_j + G_j]$, $j = K + 1, \dots, 0$, tile $[0, B]$. On block $j$ use the chart $t_j(u) := 1 - (u -
\Sigma_j)/G_j \in [0, 1]$, let $\theta_j := \{1/(2G_j)\}$, and let $\Phi$ be the map of $[0, B]$ that on block $j$ is the cell
reflection $\Psi_{\theta_j}$ of \cite[Corollary~6.2]{AK26} read in the chart $t_j$: $t_j(\Phi(u)) = \Psi_{\theta_j}(t_j(u))$.
It is defined off the non-returning sets, maps each block to itself, and is an involution.

\begin{theorem}\label{thm:NFK}
Let $s \in (0, 1)$ be a launch off a countable set.
\begin{enumerate}
\item If $s < 2(K+1)(K+2)G$, the orbit folds without reaching level $K + 2$.
\item Let $s > 2(K+1)(K+2)G$ and $u := s/2 + \frac12 - B$. If $u \in [B, 1 - B)$, the orbit folds without reaching level $K
+ 3$. Otherwise $u$ lies in
\[ I_0 := \bigl(\tfrac12 - (K + 2)G,\ \min(B, 1 - B)\bigr), \]
and the orbit is described by the following walk. Put $v := \Phi(u)$. If $v < \frac12 - (K + 2)G$ the orbit climbs to level
$K + 3$; if $v \in [\frac12 - (K + 2)G, 1 - B]$ it folds; otherwise $v \in (1 - B, B]$, and the walk is repeated from $u := 1 -
v$. Until it climbs, the orbit stays at levels $\le K + 2$. If at some stage $t_j(u)$ lies in the non-returning set of
$A(\theta_j)$, the orbit never folds.
\end{enumerate}
\end{theorem}

The proof follows the picture after Theorem~1 (Figure~\ref{fig:blocks}) and checks that each move is what the level tests of
$T_G$ allow. Its inequalities have one source: the phases fall by the odd multiples $G_j = (2j + 1)G$, so the thresholds are sums
of consecutive $G_i$, differences of squares times $G$ ($G_0 + \dots + G_j = (j + 1)^2G$), and each comparison reduces to one of
the two bounds $(K + 1)(K + 2)G < \frac12 < (K + 2)(K + 3)G$ of scale $K$ or to an inequality between integers, such as $j^2 - j \le
(K + 1)(K + 2)$ for $j \le K + 1$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig_blocks.pdf}
\caption{The normal form of Theorem~\ref{thm:NFK} at two points of scale $K = 1$, computed exactly. The bar is $[0, B]$, $B = 9G$,
tiled by the blocks of lengths $G_2 = 5G$, $G_1 = 3G$, $G_0 = G$. Each block is cut into the cells of $A(\theta_j)$, read in
the chart $t_j$, which reverses orientation; the non-returning set is orange. The arcs over a cell show $\Phi$, the
reflection of the cell in its centre. Below the bar: the zones of the landing $v = \Phi(u)$, and the start $u = s/2 + \frac12
- B$ of a launch above $s_K$. (a) $G = \frac3{68}$, on the bottom strip ($\xi = \frac{34}3$): $B < \frac12$, so the continuation
zone is empty. $I_0 = (\frac{25}{68}, \frac{27}{68})$ is the one cell of $A(\frac13)$ in block $0$, so every walk is one
excursion and folds; these are the launches of the cell $(\frac9{17}, \frac{10}{17})$ of Figure~\ref{fig:rooms}. (b) $G =
\frac7{108}$, on the upper strip ($\xi = \frac{54}7$): $B > \frac12$, and the continuation zone is $(\frac{45}{108},
\frac{63}{108}]$. Drawn is the walk of one launch, $s = \frac{897}{1009}$: excursions in blocks $1, 0, 1$ (solid: $\Phi$;
dashed: $v \mapsto 1 - v$), then it folds.}
\label{fig:blocks}
\end{figure}

\begin{proof}
\emph{The down chain.} Let $1 \le j \le K + 1$ and consider a state of room $j$, real or virtual, of height $0$ and phase $x_0
\ge G_j$, whose step up does not climb. If $x_0 < 2G_j$, then $F_j$ takes it to height $-1$ and phase $x_0 + 1 - 2G_j$, which
goes down by Proposition~\ref{prop:roomwalk}(iv), with value $y = x_0 - \frac12 - (3j + 1)G$; by
Proposition~\ref{prop:roomwalk}(iii) its step down is the second step of the virtual state of room $j - 1$ with $x_0 - h_0 = w
= y + \frac12 + jG = x_0 - G_j$. If $x_0 \ge 2G_j$, then $F_j$ takes it to height $0$ and phase $x_0 - 2G_j$. For the phases
that occur below, $x_0 \le \frac12 + (K + 2)G - \Sigma_j$, and then $x_0 - 2G_j \le \frac12 - (j + 1)G$, because this inequality
reads $(K + 2) - (3j + 1) \le \Sigma_j/G = (K + 2)^2 - (j + 1)^2$, i.e.\ $j^2 - j \le (K + 1)(K + 2)$; so the state goes down, with
$y = x_0 - 2G_j - \frac12 + (j + 1)G$, and again $w = x_0 - G_j$. In both cases the orbit passes to the virtual state of room $j
- 1$ of height $0$ and phase $x_0 - G_j$. A virtual state of room $j$ of height $0$ and phase $x_0 < G_j$ instead starts the
up-excursion of room $j$: its step $F_j$ raises the height to $1$. On the way, each virtual state, of phase $x_0 = u - \Sigma_j$ for
the top-room phase $u$ below, makes its step up to level $j + 1$ without climbing there: $x_0 \le \frac12 + (K + 2)G - \Sigma_j \le
\frac12 + (j + 1)G$, since $\Sigma_j \ge (K + 1 - j)G$. Between rooms $1$ and $0$, by Proposition~\ref{prop:roomwalk}(i) the step
down is the fold if and only if $w = y + \frac12 + G \ge G$, i.e.\ the virtual phase in room $0$ is $\ge G_0$. (For $K = -1$ room $0$ is the top room and the state is real;
Lemma~\ref{lem:firstpairAK}(i) gives the same criterion: it folds if and only if $h = 0$ and $x \ge G$.) So a state of
room $K + 1$ of height $0$ and phase $u$ with $\frac12 - (K + 2)G < u \le \frac12 + (K + 2)G$ \textup{(}it neither goes down
nor climbs\textup{)} either starts the up-excursion of room $j$ from the phase $x_0 = u - \Sigma_j$, when $u - \Sigma_j \in [0, G_j)$, or
folds, when $u \ge B$.

\emph{Transit up.} By Lemma~\ref{lem:firstpairAK}(iii) at $G' = G_j$ and Proposition~\ref{prop:roomwalk}(iv), the
up-excursion of room $j$ from $x_0$ meets no level test until it returns to height $0$, which it does, if $\tau_{\theta_j} <
\infty$ at its start, at a phase $x \in [1 - G_j, 1)$; and that state does not go down. Every return, or entry by
Proposition~\ref{prop:roomwalk}(ii), into a room $i \le K$ is at a phase $\ge 1 - (i + 1)^2 G$ (as $1 - G_j \ge 1 - (j + 1)^2G$
and $1 - (i + 1)^2G - G_{i+1} = 1 - (i + 2)^2G$), and $1 - (i + 1)^2G > \frac12 + (i + 1)G$ if and only if $(i + 1)(i + 2)G <
\frac12$, which holds for $i \le K$ by the upper bound of scale $K$. So by Proposition~\ref{prop:roomwalk}(ii) the orbit
climbs straight back to room $K + 1$, which it enters at height $0$ and phase $u^+ := x - \Sigma_j$.

\emph{Charts.} The start of the excursion has the coordinate $1 - x_0/G_j = t_j(u)$ in Lemma~\ref{lem:firstpairAK}(iii), and its landing
satisfies $(x - 1 + G_j)/G_j = \Psi_{\theta_j}(t_j(y))$. With $v := 1 - u^+ = 1 - x + \Sigma_j$ this reads $t_j(v) =
\Psi_{\theta_j}(t_j(u))$, i.e.\ $v = \Phi(u)$.

\emph{The walk.} Let $u$ be the phase of a state of room $K + 1$ of height $0$, with $\frac12 - (K + 2)G < u \le \frac12 + (K + 2)G$. If $u
\ge B$ it folds. If $u < B$ it lies in a block $j$; if $t_j(u)$ is in the non-returning set of $A(\theta_j)$, the orbit stays
in room $j$ at heights $\ge 1$ forever (Lemma~\ref{lem:firstpairAK}(iii), Proposition~\ref{prop:roomwalk}(iv)) and never
folds; otherwise it re-enters room $K + 1$ at height $0$ and phase $u^+ = 1 - \Phi(u)$. By Proposition~\ref{prop:roomwalk}(ii)
it climbs to level $K + 3$ if $u^+ > \frac12 + (K + 2)G$. Otherwise, since $u^+ \ge 1 - B > \frac12 - (K + 2)G$ (as $(K + 1)(K +
2)G < \frac12$), $u^+$ is again such a state: it folds if $u^+ \ge B$ and starts a new excursion if $u^+ < B$. With $v := \Phi(u)$
these three cases are $v < \frac12 - (K + 2)G$, $v \in [\frac12 - (K + 2)G, 1 - B]$ and $v \in (1 - B, B]$.

\emph{The launch.} The launch $(0, s/2)$ is the state of room $0$ of height $0$ and phase $y_0 := s/2 + \frac12 - G$. By
Proposition~\ref{prop:roomwalk}(ii) and induction on $j$, the orbit reaches room $j$ at height $0$ and phase $y_j := s/2 +
\frac12 - (j + 1)^2G$ (as $y_j - G_{j+1} = y_{j+1}$), and it climbs from room $j$ if and only if $y_j > \frac12 + (j + 1)G$,
i.e.\ $s > 2(j + 1)(j + 2)G$. If it does not climb from room $j \le K$, it does not go down there either ($y_j > \frac12 - (j +
1)G$, as $s/2 > j(j + 1)G$), and it folds down the chain of rooms $j, j - 1, \dots, 0$, by the argument of the down chain with
$K + 1$ replaced by $j$ (the condition on the route is now $i^2 - i \le j(j + 1)$): for that it needs $y_j \ge (j + 1)^2G =
G_0 + \dots + G_j$, which follows from $s/2 > j(j + 1)G$ and $(j + 1)(j + 2)G \le \frac12$. Such an orbit reaches at most
level $j + 1 \le K + 1$; this is (i). If $s > 2(K + 1)(K + 2)G$, the orbit enters room $K + 1$ at height $0$ and phase $u =
y_{K+1} = s/2 + \frac12 - B$, and $\frac12 - (K + 2)G < u < 1 - B < \frac12 + (K + 2)G$, the last inequality being $(K + 2)(K +
3)G > \frac12$, the lower bound of scale $K$. So the walk applies to $u$: if $u \ge B$ it folds at once, and otherwise $u \in
I_0$.
\end{proof}

For $K = -1$ there is one room: $B = G$, block $0$ is $[0, G]$ with $\theta_0 = \{1/(2G)\}$, $I_0 = (\frac12 - G, G)$, and the walk
is Lemma~\ref{lem:firstpairAK}(iv): one excursion, after which the orbit folds or climbs to level $2$. For $K = 0$ there are two
rooms: $B = 4G$, block $1$ is $[0, 3G]$ with $\theta_1 = \{1/(6G)\}$, block $0$ is $[3G, 4G]$ with
$\theta_0 = \{1/(2G)\}$, and $I_0 = (\frac12 - 2G, \min(4G, 1 - 4G))$. The continuation zone $(1 - B, B]$ is empty when $B \le
\frac12$, i.e.\ $\xi \ge (K + 2)^2$: on the bottom and middle strips an orbit makes at most one excursion, and only above
them is the walk a ping-pong of $\Phi$ with $u \mapsto 1 - u$.
Climbs to level $K + 3$ do occur (for instance at $G = \frac1{33}$, on the middle strip of scale $2$, and at $G =
\frac{1020}{22931}$, on the bottom strip of scale $1$); after the
climb the orbit has left the rooms that Theorem~\ref{thm:NFK} describes. The cells along which no launch climbs to level $K + 3$
are those that \emph{stay at scale $K$} \cite[Def.~2.3]{TGI}.

\section*{Use of AI}
This paper --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The author takes responsibility for its content.

\end{document}